\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks,pdftitle={Three-halves windows for one-sided detection under a global pole count},pdfauthor={Robert Barritz}]{hyperref}
\input{glyphtounicode}\pdfgentounicode=1
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\Var}{Var}
\newcommand{\ellog}{\ell}
\PaperTitle{Three-halves windows for one-sided detection under a global pole count}
\PaperAuthors{Robert Barritz}\PaperPublicVersion{1}\PaperEditionDate{1 December 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
A real, absolutely summable exponential expansion with an
\(O(e^{\theta u})\) remainder and a pole to the right of \(\theta\) has exponentially large
weighted positive mass in every sufficiently late forward window of length \(C(\log(2+U))^{3/2}\),
assuming conjugate symmetry, positive real residues and a global \(O(T\log T)\) pole count.
The constant may depend on the expansion and threshold. The matching lower bound depends on the candidate counterexample theorem in \cite[Theorem~1]{seven}. The upper bound comes from a positive filter: within each dyadic
frequency band we replace part of a uniform zero distribution by prescribed zeros, round the
remaining mass to auxiliary zeros, and recover a positive density by Fourier inversion under
every real exponential tilt.
\end{abstract}
\PaperAssuranceStatus{All proved results in this paper are formalized and verified in Lean. The upper bound uses only the global pole count among the counting hypotheses. The matching lower bound assumes the counterexample theorem of the earlier local-density paper. Both principal results retain candidate status pending further mathematical review. No qualified human mathematical reading is documented.}

\section{The detection window}
Fix \(0<B<2\) and \(\theta<B\). Let \(g\) be real and locally integrable on \([0,\infty)\), with
\begin{equation}\label{exp}
 g(u)=\sum_{\rho\in\mathcal S} a_\rho e^{\rho u}+O(e^{\theta u}),\qquad
 \sum_\rho |a_\rho|<\infty .
\end{equation}
The distinct exponents are finite in bounded height ranges, with
\(0\le\Re\rho\le B=\sup_\rho\Re\rho\). Coefficients are nonzero, respect conjugation
together with the spectrum, and are positive for real \(\rho\). Put
\[
 \ellog(t)=\log(2+t),\quad N(T)=\#\{\rho:0\le\Im\rho\le T\},\quad
 I_\theta(U,w)=\int_U^{U+w} e^{-\theta u}\max(g(u),0)\,du .
\]
The range of \(B\) matches the imported obstruction; the filter uses only a fixed strip bound. To the right of \(\theta\) the exponents give actual simple poles of the Laplace transform.
Indeed the series of partial fractions, obtained initially to the right of \(B\), converges
normally on compact sets away from the exponents, and the remainder transform is holomorphic
to the right of \(\theta\).

\begin{theorem}[Global-count window]\label{main}
If \(N(T)\ll_g(1+T)\ellog(T)\), then there exist \(C,d>0\), depending on the fixed expansion
and \(\theta\), such that for every sufficiently large \(U\),
\begin{equation}\label{result}
 I_\theta(U,C\ellog(U)^{3/2})\ge e^{dU}.
\end{equation}
Assuming the obstruction of \cite[Theorem~1]{seven}, the following classification holds. For a prescribed positive finite width \(H(U)\), every expansion in this class satisfies
\(I_\theta(U,H(U))\ge e^{dU}\) eventually for some \(d>0\) if and only if
\(H(U)/\ellog(U)^{3/2}\to\infty\).
\end{theorem}

The distinction between the two quantifiers is essential. Each series gets its own
multiple in \eqref{result}. If a prescribed width has a bounded-ratio subsequence,
one can choose a series after fixing that bound and those starting points
\cite[Theorem~1]{seven}. The problem is the upper bound when many poles occupy a single
unit interval and the top real part need never be reached. The previous global estimate
had width of order \(\ellog(U)^2/\log\ellog(U)\) \cite[Theorem~1]{six}.
A unit-height count gives a different upper theorem \cite[Theorem~2]{seven}.
Related finite-frequency estimates include the reciprocal-frequency bound of Kozma and
Oravecz \cite[Theorems~1--2]{ko} and the multiband comparison of Kadlec
\cite[\S4]{kadlec}. The detection problem belongs to the Landau oscillation tradition.
For polynomials with nonnegative coefficients, Obrechkoff's sector inequality limits how many
zeros can lie near the positive ray. Bergweiler and Eremenko characterize limiting zero
distributions \cite{be}. Here each prescribed root must occur in an individual filter.

Here is the mechanism for the gain. A band at height \(X\) containing \(n\) targets draws
on a background of zeros of density comparable to \(L\). Each target removes a Cauchy
distribution of scale about \(n/L\). Truncating that distribution at a distance comparable
to \(X\) costs only \(O(n^2/(LX))\) in the upper bound on logarithmic magnitude. Smoothing
at scale \(1/X\) pays for this error with support \(O(n^2/(LX^2))\). Through height \(T\)
these costs sum to \(O((\log T)^3/L)\). The two delicate points are passing from a density
to actual zeros without a spacing assumption, and turning the smoothed entire function
into a \emph{positive} filter even at points very close to its support edges.

\section{A finite positive filter}
Use the bilateral transform \(\int e^{su}\,d\mu(u)\). The span of a measure is the
length of the smallest closed interval carrying it.
\begin{theorem}[Finite filter]\label{finite}
Fix \(K,C_0>0\), put \(J=\lceil\log_2(2+T)\rceil\), \(L=J^{3/2}\) and
\(X_0=2^{\lceil10\log_2 J\rceil}\). Take a finite conjugate-symmetric multiset
with \(|\Re s|\le K\), \(X_0\le|\Im s|\le T\) and at most \(C_0 JX\) upper nodes
in each dyadic octave \([X,2X)\). For all sufficiently large \(J\) a positive probability
of span \(O_{C_0,K}(L)\) annihilates the list with its multiplicities. It may also be chosen
on every sufficiently fine uniform time grid, with mesh threshold depending on the list.
\end{theorem}

The cutoff is asymptotic: \(T\le 2^J-2\) while \(X_0\) is the smallest power of two
at least \(J^{10}\). For \(2\le J\le60\), \(X_0>T\); the first potentially occupied
case is \(J=61,\ X_0=2^{60}\). This feasibility threshold does not give the onset
of the estimates below. The empty list is immediate. Separate the remaining octaves by parity of \(\log_2 X\).
Within one color the enlarged intervals \([0.8X,2.2X]\) are disjoint. We construct one
filter per nonempty color and convolve them. In the proof \(b\) denotes a real observation
tilt and \(b_i+i\gamma_i\) an upper target. The uniform probability on \([-v,v]\) has
transform \(U_v(s)=\sinh(vs)/(vs)\), continued at zero. Start from \(U_L\), whose nonzero
zeros form the grid \(ikh\), \(h=\pi/L\). This is a frequency grid.

\subsection{Continuous redistribution}
For a band with \(n\) upper targets set \(a=\max(1+K,A n/L)\), \(r=X/8\), with \(A\) a
sufficiently large absolute constant. Uniformly \(a=o(X)\) as \(J\to\infty\). At each
\(\gamma_i\) start with the translated Cauchy probability \(p_a(v)=a/(\pi(a^2+v^2))\).
Its logarithmic potential satisfies
\begin{equation}\label{cauchy}
 \int p_a(v)\log|b+i(t-\gamma_i-v)|\,dv
 =\tfrac12\log\big((|b|+a)^2+(t-\gamma_i)^2\big)
 \ge\log|b+it-b_i-i\gamma_i|.
\end{equation}
The inequality uses \(|b-b_i|\le |b|+a\). For \(b>0\), differentiation in \(b\) reduces the identity to convolution of two Poisson
kernels (their Fourier multipliers are \(e^{-a|\xi|}\) and \(e^{-b|\xi|}\)).
After subtracting \(\log b\) the constant is fixed at infinity. Evenness and local
integrability of the logarithm give the other tilts.

Truncate \(p_a\) at \(|v|=r\) and replace the omitted mass by uniform density on
\(r/2\le|v|\le r\). The resulting even probability \(p\) is bounded by \(c/a\) and
\(\int v^2p(v)\,dv\le c ar\), since the omitted mass is \(O(a/r)\). The excess of
the atom's potential over that of the translated \(p\) is at most \(c a/r\) everywhere.
Indeed the change on the right side of this upper estimate is the tail potential minus
the wing potential. In units of \(r\) their masses agree, so the factors \(\log r\)
cancel. After division by \(a/r\), the tail density is bounded by \(c/v^2\) outside
\([-1,1]\), and the wing density is bounded on a compact set. Subtract
\(\log(1+|z|)\) inside both potentials. The positive contribution of the tail is bounded
by its \(\log(1+|v|)\) moment. For the wing, the negative contribution is bounded by
integrability of the logarithm for bounded \(z\), and by the distance comparison for
\(|z|\ge 2\). This gives the claimed sign and uniformity for complex \(z\).

\subsection{Rounding to zeros}
Take the interval \(I\) with half-grid endpoints immediately outside
\([7X/8,17X/8]\). Its constant background density \(1/h\) has mass equal to the number
of grid points inside it. From that density subtract \(\sum_i p(v-\gamma_i)\).
The omitted mass is at most \(2a/(\pi r)\), so
\(n\|p\|_\infty\le (Ah)^{-1}(1+2(a/r)^2)\).
Fix \(A\ge 6\), then increase \(J\): \(a/r\le8(1+K)/X+8AC_0/\sqrt J\)
is eventually at most one. The residual density lies between \(1/(2h)\) and \(1/h\).
Its mass \(m\) is an integer. Put an auxiliary frequency at each quantile of mass
\(k+1/2\), \(0\le k<m\). Replace the grid zeros over \(I\) by the \(n\) target zeros
and these \(m\) imaginary-axis zeros, and make the conjugate replacements below the axis.
Let \(R_X(s)\) be the monic ratio of the products of new linear factors to old ones.
The counts agree, \(R_X(b)>0\) on the real line, and \(U_L\prod_X R_X\) is entire:
one old simple grid zero pays each denominator before the new multiplicities are counted.

\begin{lemma}[Rounded potential and derivatives]\label{round}
Put \(E_X=J^4+n a/X\) and \(\lambda_X=X+|b|\). If \(D_X(s)\) is the distance to the
old zeros in the two intervals, then
\begin{equation}\label{globalR}
 \log|R_X(s)|\le c E_X+\log_+(h/D_X(s)).
\end{equation}
For some fixed \(\eta>0\), there is a branch \(d_X=\log R_X\), real at \(b\), on
\(|s-b|\le\eta\lambda_X\), with
\begin{equation}\label{localR}
 |d_X(b)|\le c E_X,\qquad |d_X''(s)|\le c E_X/\lambda_X^2 .
\end{equation}
Constants are uniform in the spacings and in \(b\).
\end{lemma}
\begin{proof}
For \eqref{globalR}, the continuous comparison costs \(O(na/X)\) by \eqref{cauchy}
and truncation. Each quantile count differs from its residual cumulative mass by at
most one, and the endpoint discrepancy vanishes. The same statements hold for the old
grid and its background. Clip the log-distance kernel below at \(\log h\). Along \(I\)
it first decreases and then increases, with total variation
\(O(1+\log(2+X/h))\): distance is Lipschitz and the clipped minimum is at least \(h\)
before taking logs. More precisely, if \(D_{\min},D_{\max}\) are the extreme distances,
the variation is bounded by \(2\log[(h\vee D_{\max})/(h\vee D_{\min})]
\le 2\log(1+|I|/h)\). Here \(\vee\) denotes the maximum. Integration by parts gives this error for each count. Clipping
changes either density integral by \(O(h^{-1}\int_{-h}^h\log(h/|v|)\,dv)=O(1)\).
For the numerator atoms clipping is an upper bound. Restoring the denominator can
cost \(\log_+(h/D_X(s))\) at the nearest point. Any second point within \(h\) is at
distance at least \(h/2\). The reflected interval has the same estimates and at most
one grid point in total is within \(h/3\). The variation costs are absorbed by \(J^4\).

For \eqref{localR} take \(\eta\) sufficiently small. Throughout the disk all segments
from \(i\gamma_i\) to its removal and to its target are at distance \(\gg\lambda_X\);
the same holds after reflection. Indeed for any point \(z\) on those segments
\[
 |s-z|\ge \max(|b|-K,7X/8-h)-\eta(X+|b|)\gg X+|b|
\]
once \(X_0\ge 10(K+1)\) and \(\eta\) is sufficiently small and absolute. For the log kernel and its derivative of order \(k=2\),
the displacement by \(b_i\) costs \(O_k(K/\lambda_X^{k+1})\), also with \(k=0\).
The difference for the removal relative to its center costs
\(O_k(aX/\lambda_X^{k+2})\) by Taylor's formula, evenness and the second moment.
Quantizing either density costs \(O_k(X/\lambda_X^{k+1})\) by discrepancy applied to
the differentiated kernel. Summing the first two errors over \(n\) nodes proves the
estimates since \(a\ge K\) and \(X\le\lambda_X\). At order zero only real log values
are needed at \(b\); at order two the comparison bounds the complex derivative.
\end{proof}
\section{Positivity by tilted inversion}
For the current color let \(\mathcal X\) consist of its occupied octaves together with
\(X_0\), counted once. If \(X_0\) is an extra block, set \(R_{X_0}=1\), \(E_{X_0}=J^4\).
Put \(m_X=\lceil M E_X\rceil\), with \(M\) a fixed constant to be chosen, and set
\[
 F_0(s)=U_L(s)\prod_{X\in\mathcal X}U_{1/X}(s)^{m_X},\qquad
 R(s)=\prod_{X\in\mathcal X}R_X(s),\qquad F(s)=F_0(s)R(s).
\]
The support budget is
\begin{equation}\label{budget}
 S=L+\sum_X m_X/X\ll_{C_0,K,M} L+J^4/X_0+J/X_0+J^3/L\ll L .
\end{equation}
Indeed \(na/X^2\ll_K n/X^2+n^2/(LX^2)\); use \(n\le C_0 JX\) on \(O(J)\)
octaves. For example, placing \(j2^j\) targets in a unit interval in every
octave \(X=2^j\) costs \(O(\sum_{j\le J}j^2/L)\) for the quadratic term.
Adding both shifted lists changes its constant only.

Initially \(F\) gives a \emph{signed} continuous density \(f\) on \([-S,S]\).
Indeed after pole removal it is entire, and outside a list-dependent disk \(R\) is
bounded. The uniform factors give a bound \(C(1+|s|)^{-3}\exp(S|\Re s|)\) there.
Vertical contour translation in Fourier inversion gives the stated support and identifies
the inverse of \(F(b+it)\) with \(e^{bu}f(u)\). Conjugation makes \(f\) real.
All positivity estimates below are uniform even though this support-only argument may
use list-dependent constants.

\subsection{Uniform estimates in the tilt}
For each real \(b\) define
\[
 \lambda_0=X_0+|b|,\quad l=(L^{-1}+|b|)^{-1},\quad V=\sum_X m_X/\lambda_X^2,
 \quad r_b=(\log R)'(b).
\]
Let \(\Phi(t)=F_0(b+it)/F_0(b)\) and \(\Psi(t)=F(b+it)/F(b)\); both denominators
are positive. A uniform law of half-width \(v\) tilted by \(e^{bu}\) has variance at
most \(c/\lambda^2\), \(\lambda=v^{-1}+|b|\), and normalized transform bounded by
\[
 \min(1,c\lambda/|t|),\qquad
 \exp\{-c_1\min(1,t^2/\lambda^2)\}.
\]
To verify uniformity, scale distance from the favored endpoint by \(\lambda\).
At bounded \(v|b|\) the resulting laws form a compact family with variances bounded
away from zero. At \(v|b|\to\infty\) they converge, with their first three moments,
to the mean-one exponential law by integration of the truncated exponential density.
Taylor expansion of the squared modulus at zero gives quadratic contraction. Each law,
including the limit, has modulus strictly below one at nonzero frequencies, giving
uniform contraction on compact annuli in \(t/\lambda\). The explicit sinh formula
gives \(c\lambda/|t|\) for the tail (use \(|b|\coth(v|b|)\ll\lambda\) by continuity
also at zero). In particular \(U_L\) contributes a factor at most \(c/(1+l|t|)\).

\begin{lemma}[Tilted comparison]\label{comparison}
There is a fixed sufficiently large \(M\) such that, uniformly in real \(b\),
the inverse-transform error between \(\Psi\) and \(e^{itr_b}\Phi\) in supremum norm is at most
\[
 \frac{c/M+o_{J\to\infty}(1)}{l+\sqrt V}.
\]
Here \(c\) is independent of \(M\); the onset may depend on \(M,C_0,K\).
\end{lemma}
\begin{proof}
On \(|t|\le\eta\lambda_0\), subtract \(itr_b\) from
\(\sum_X(d_X(b+it)-d_X(b))\). The complex remainder has modulus at most
\((c/M)Vt^2\) by \eqref{localR}. The uniform factors in \(\Phi\) contract by
\(\exp(-c_2 Vt^2)\) in this range. Using \(|e^z-1|\le |z|e^{|z|}\) gives
\[
 |\Psi(t)-e^{itr_b}\Phi(t)|
 \le \frac{c}{M}\frac{Vt^2 e^{-c_2Vt^2/2}}{1+l|t|}.
\]
Its integral is \(O(1/[M(l+\sqrt V)])\): using respectively \(1+l|t|\ge 1\) and \(1+l|t|\ge l|t|\), then scaling by \(\sqrt V\), gives bounds
\(O(1/\sqrt V)\) and \(O(1/l)\) for the integral without \(1/M\).

For the rest of the line split the octaves \emph{at the observation frequency}.
If \(|t|\le\eta\lambda_X\), the real log cost for \(R_X(b+it)/R_X(b)\) is at
most \(cE_Xt^2/\lambda_X^2\), since its linear term is imaginary. Otherwise
\eqref{globalR} and \eqref{localR} give cost \(cE_X\) apart from the nearest pole.
In particular \(-d_X(b)\le cE_X\) bounds the denominator cost. This cost is at most \(c_\eta E_X\min(1,t^2/\lambda_X^2)\).
If \(s=b+it\) is within \(h/3\) of a removed grid point \(ikh\), then
\[
 |U_L(s)|/U_L(b)\le c\,|s-ikh|/h .
\]
Indeed \(\sinh(Ls)=(-1)^k\sinh(L(s-ikh))\), \(|s|\ge 2h/3\) and \(U_L(b)\ge1\).
This pays the only unbounded pole loss; take the removable limit at equality.
The bounded losses at other blocks fit in \(E_X\).

Once the pole has been paid for we use no tail decay from \(U_L\). Reserve four \(X_0\) smoothing factors for an integrable tail and take \(M\)
large enough that the other contractions dominate all block costs. For both
\(|\Psi|\) and \(|\Phi|\) the resulting bound is
\[
 c(1+|t|/\lambda_0)^{-2}
 \exp\!\left(-c_3\sum_X m_X\min(1,t^2/\lambda_X^2)\right).
\]
The four reserved factors give power \(-4\), of which \(-2\) suffices. On \(|t|>\eta\lambda_0\) its integral is \(O(\lambda_0 e^{-c_\eta m_{X_0}})\).
This is \(o(1/(l+\sqrt V))\) \emph{uniformly}:
\(\lambda_0 l\le1+X_0 L\) and \(\lambda_0\sqrt V\le\sqrt{\sum_Xm_X}\le e^{O_{C_0,K,M}(J)}\),
whereas \(m_{X_0}\ge M J^4\). Sum the two integrals and apply Fourier inversion
with factor \(1/(2\pi)\).
\end{proof}

\subsection{Why the comparison reaches the edges}
The tilted baseline law has mean \(\mu_b=(\log F_0)'(b)\) and variance at most
\(c(l^2+V)\). Its density \(p_b\) is log-concave: the tilt factors through the convolution
and adds a linear term to each log density. Convolution preserves log-concavity by the marginal and convolution theorems \cite[Theorems~6--7]{prekopa}.
At the mean, Jensen's inequality and the entropy bound obtained by comparison to the
Gaussian with the same mean and variance give
\[
 \log p_b(\mu_b)\ge\int p_b\log p_b
 \ge -\tfrac12\log(2\pi e\,\Var(p_b)).
\]
Thus the reference density is at least \(c_4/(l+\sqrt V)\) precisely where it is needed.
With the positive exponential convention, the inverse of \(e^{itr_b}\Phi(t)\) is \(p_b(u-r_b)\); at \(u=\mu_b+r_b\) its argument is the baseline mean.
The constants are chosen in the following order. Fix the absolute \(A,\eta\) in the
rounding argument. Fix an absolute \(M\) so the near-zone Taylor cost uses at most half
the Gaussian decay, the far-zone contractions absorb the block costs, and \(c/M<c_4/2\).
Only then increase \(J\) depending on \(K,C_0,M\), so the truncation and strip estimates
hold and the uniform tail error is below \(c_4/4\) in units of \(1/(l+\sqrt V)\).
Thus the support constant in \eqref{budget} depends only on \(K,C_0\). The inverse of \(\Psi\), namely \(e^{bu}f(u)/F(b)\), is strictly
positive there for \emph{every} real \(b\).

The map \(b\mapsto\mu_b+r_b\) is continuous. Each tilted uniform mean tends to its
favored endpoint at infinite tilt, and \(R'/R\to0\) on the real axis since \(R\) is
a finite monic rational product of equal degrees. Hence the two limits of the map
are \(-S\) and \(S\). The intermediate value theorem reaches every point of the open
support interval without assuming monotonicity of the map. Continuity gives nonnegativity
at its endpoints. Normalize by \(F(0)\), translate to a forward interval, and convolve
the color filters.

For the grid assertion, form the real moment vector of all target exponentials on
this interval, adding their time-weighted powers for prescribed derivatives.
Zero lies in the relative interior to the convex hull of this curve in its linear span. Otherwise a
nonzero supporting linear functional there gives a nonnegative real analytic function
of zero average against the constructed probability. It vanishes on an open interval
of positive density and hence identically, a contradiction. By uniform continuity
the support functions of sufficiently fine grid hulls differ uniformly from the
continuous one by less than its interior-ball radius. Also take \(\delta<\pi/T\) so distinct targets have distinct exponential images. The hulls contain zero and give
nonnegative weights \(q_k\) on grid points \(k\delta\) in the forward support interval.
Write \(P(z)=\sum_k q_k z^k\). At \(z=e^{\delta s_i}\ne0\), the derivative moments give
\(\delta^j(z\partial_z)^jP(z)=0\) for \(0\le j<m_i\), where \(m_i\) is the prescribed multiplicity.
The coefficient of \(P^{(j)}(z)\) in the Euler derivative is \(z^j\), so induction gives \(P^{(j)}(z)=0\) throughout this range. The grid choice bounds \(\delta\deg P\) by the span.
This completes the proof of Theorem~\ref{finite}.

\section{Detection on every late interval}
We give the transfer to \eqref{result} to track the surviving amplitude and window
origin; the selection and tail argument follow \cite[\S5]{six}. Choose
\(\theta<\sigma<B\). Select a real exponent above \(\sigma\) of largest real part if one exists.
Otherwise select \(\rho_*=\beta_*+i\omega\) of least positive ordinate among upper
exponents above \(\sigma\). In either case write \(\beta_*=\Re\rho_*\).
We average the expansion normalized by \(e^{-\beta_*u}\).

Take \(T=U+|\omega|\) (set \(\omega=0\) for real selection), and use the cutoff \(X_0\)
of Theorem~\ref{finite} for that \(T\). For unwanted upper pairs above \(\sigma\) with
\(2X_0+2|\omega|\le\gamma\le U\), impose the three nodes
\((\beta-\beta_*)+i(\gamma+j\omega)\), \(j=0,\pm1\), and their conjugates.
The strip bound is fixed, and the global count bounds the augmented octave count by
\(O_g(JX)\). Translate the filter forward. At a nonreal selection reweight it by
\(1+\cos(\omega v-\phi)\); the three zeros preserve each unwanted cancellation.
With \(D(t)=\int e^{itv}\,d\mu(v)\), the unnormalized selected multiplier is
\(D(\omega)+e^{-i\phi}D(2\omega)/2+e^{i\phi}/2\). Its squared modulus averaged
over four quarter-turn phases is at least \(1/4\). Choose a phase with numerator of modulus at least \(1/2\). If its mass were zero, the nonnegative weight would vanish \(\mu\)-almost everywhere and the numerator would be zero. The mass is at most two, so normalization retains modulus at least \(1/4\).
A real selection already has multiplier one; the three equal shifted nodes then impose redundant multiplicities within the count budget.

Remove each remaining unwanted low upper pair with masses proportional to
\(1,\exp(-(\beta-\beta_*)\pi/\gamma)\) at \(0,\pi/\gamma\).
Their convolution costs \(O_g(1+(\log X_0)^2)\) by dyadic summation.
For large \(\gamma\) its individual normalized selected modulus is at least
\(\cos(\pi\omega/(2\gamma))\) by projection onto the half-angle.
For \(\gamma\ge 2\omega>0\), minus the logarithm of this cosine is
\(O_\omega(\gamma^{-2})\). Dyadic summation gives \(\sum_{\gamma\ge 2\omega,\ \gamma>0}
\gamma^{-2}<\infty\), so every partial product over these pairs has the same positive
lower bound. The finitely many remaining nonzero factors cost only a fixed constant. A finite low factor can kill the
selection only for equal weights and opposite phases. Minimality gives
\(\gamma\ge\omega\), so this would duplicate the selected exponent. In the real
case keep all real terms above \(\sigma\), which have positive coefficients.

Lastly convolve \(\lceil(B-\beta_*+\epsilon)U/\log 2\rceil\) uniforms on
\([0,8/U]\) for fixed \(\epsilon>0\). Each normalized-exponent multiplier at height
\(\gamma>U\) is at most \((1+e^{8(B-\beta_*)/U})/8<1/2\) eventually by integration.
At the selected mode each has modulus \(1-O_\omega(U^{-2})\). Total extra span is
bounded and the final probability density is bounded by \(U/8\).
The full forward span is \(W=O_{g,\theta}(\ellog(U)^{3/2})\).
On each finite averaging interval the exponential series converges absolutely and uniformly by \(\sum|a_\rho|<\infty\) and the common real-part bound. Termwise averaging is thus valid. At an origin \(t=U+O_g(1)\) the earlier filters cost the high tail at most
\(e^{(B-\beta_*)W}\); after the last convolution its contribution is
\(O_g(e^{-\epsilon U+O_g(W+1)})\). Lower real parts and the remainder tend to
zero after normalization since \(\sigma<\beta_*\). For each given \(U\), translate
the origin forward by at most one selected period to align the surviving cosine;
the real case needs no translation. The positive part of the normalized expansion
therefore has average bounded below by a fixed \(c>0\). The translated probability \(\nu\) is supported in the claimed forward window and has density at most \(U/8\). Since \(u\ge U\) there,
\[
 c\le\int e^{-\beta_*u}\max(g(u),0)\,d\nu(u)
 \le \frac{U}{8}e^{-(\beta_*-\theta)U} I_\theta(U,C\ellog(U)^{3/2}).
\]
This proves \eqref{result} for any fixed \(0<d<\beta_*-\theta\).

If \(H(U)/\ellog(U)^{3/2}\to\infty\), monotonicity of the integral gives the
prescribed-width assertion. Otherwise choose a bounded-ratio subsequence and fix a
constant above its ratios. The single series supplied by \cite[Theorem~1]{seven}
for that constant and sequence has the same global count and is strictly negative
on a subsequence of the closed windows. This proves necessity and Theorem~\ref{main}.

\section*{Verification and attribution}
Under the author's AI Assisted Mathematical Research Public Release Standard
(AIM-R v2.6, editorial edition 2 \cite{aimr}), both theorems have candidate status.
GPT and Codex developed the argument and its Lean formalization. Claude suggested the investigation and reviewed an earlier draft. A fresh GPT review examined the Version 1 argument and its support.
The presentation follows the readability companion \cite{read}. The Lean source, independent rebuild evidence and finite checks accompany \path{verification/report.pdf} in
\path{global-three-halves-v1-support.zip}. Original material is dedicated under
CC0 1.0 Universal. Corrections: \url{https://tally.so/r/XxVr7O}.


\begin{thebibliography}{9}
\bibitem{aimr} R. Barritz, \emph{AI Assisted Mathematical Research Public Release Standard},
v2.6, editorial edition 2 (2026). \url{https://doi.org/10.5281/zenodo.23844700}.
\bibitem{read} R. Barritz, \emph{Organization and readability of mathematical papers prepared with AI}
(2026). \url{https://doi.org/10.5281/zenodo.23844043}.
\bibitem{seven} R. Barritz, \emph{Quiet windows of logarithmic order three halves and a sharp local pole-count criterion},
v1 (2026). \url{https://doi.org/10.5281/zenodo.24654680}.
\bibitem{six} R. Barritz, \emph{Subquadratic windows for one-sided detection under a global pole count},
v2 (2026). \url{https://doi.org/10.5281/zenodo.24629792}.
\bibitem{be} W. Bergweiler and A. Eremenko, Distribution of zeros of polynomials with positive
coefficients, \emph{Ann. Acad. Sci. Fenn. Math.} 40 (2015), 375--383.
\url{https://doi.org/10.5186/aasfm.2015.4022}.
\bibitem{kadlec} R. Kadlec, \emph{Five-checker machine-verified results on Alp\"oge's Riemann hypothesis architecture},
Hexagon 2611.01152v1 (2026). \url{https://hexagonmath.org/2611.01152v1}.
\bibitem{ko} G. Kozma and F. Oravecz, On the gaps between zeros of trigonometric polynomials,
\emph{Real Anal. Exchange} 28 (2002/03), 447--454. \url{https://arxiv.org/abs/math/0601021}.
\bibitem{prekopa} A. Pr\'ekopa, On logarithmic concave measures and functions,
\emph{Acta Sci. Math. (Szeged)} 34 (1973), 335--343.
\url{https://rutcor.rutgers.edu/Prekopa/pdf/SCIENT2.pdf}.
\end{thebibliography}
\end{document}